\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{tgtermes}
\usepackage{tgheros}
\DeclareUnicodeCharacter{2124}{\ensuremath{\mathbb{Z}}}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb{N}}}
\DeclareUnicodeCharacter{2223}{\ensuremath{\mid}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{00AC}{\ensuremath{\neg}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2211}{\ensuremath{\sum}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2260}{\ensuremath{\ne}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2194}{\ensuremath{\leftrightarrow}}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\usepackage{fancyvrb}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\title{Two conjectures of Keith on partitions with short profile steps}
\hypersetup{pdftitle={Two conjectures of Keith on partitions with short profile steps},pdfauthor={Yufeng Liu}}
\author{Yufeng Liu\\ Hokkaido University\\ \texttt{yufengliu2025@gmail.com}}
\newcommand{\REPOSTATUS}{commit \texttt{da2c2ba}}
\date{20 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $P_N(q)$ be the generating function of partitions with largest part at most $N$ in which every nonzero part occurs at most twice, consecutive distinct parts differ by at most $2$, and the smallest part of any nonempty partition differs from $0$ by at most $2$. Keith proved that $1+q+q^2$ divides $P_{3k+1}$, that $(1+q+q^2)^2$ divides $P_{3k+2}$, and that $P_{3k}\equiv(-2)^k \pmod{1+q+q^2}$. He conjectured that these divisibilities are strict, gave conjectural formulas for $P_{3k}$ and $P_{3k+1}$ modulo $(1+q+q^2)^2$, and conjectured that $1+q^3+q^6$ divides $P_N$ exactly once precisely when $N\equiv7\pmod 9$, together with a congruence $P_{3k}\equiv P_{3k+3}\equiv P_{3k+6}\pmod{1+q^3+q^6}$ for every $k\ge0$. We prove the first conjecture and the first part of the second in full. For the congruence in the second part we give the complete classification: it holds if and only if $3\mid k$. All results are formalized in Lean~4 and checked by the Lean kernel.
\end{abstract}

\section{Introduction}

Following Keith \cite{keith}, a partition is \emph{$3$-distinct} if each nonzero part occurs fewer than $3$ times, and \emph{$3$-flat} if consecutive parts differ by less than $3$, ``including the final positive difference'', so that the smallest part of any nonempty partition is $1$ or $2$. Let $P_N(q)$ denote the generating function of $3$-distinct, $3$-flat partitions with largest part at most $N$; in \cite{keith} this is $P^{3,3;N}_{D,F}(q)$. Write
\[
\Phi_3=1+q+q^2,\qquad \Phi_9=1+q^3+q^6,\qquad A_N=1+q^N+q^{2N},\qquad B_N=q^N+q^{2N}.
\]
All divisibilities and congruences below are in $\mathbb Z[q]$. Directly from the definition, $P_0=1$, $P_1=\Phi_3$ and $P_2=\Phi_3(1+q^2+q^4)$. Keith shows that, for $N\ge3$,
\begin{equation}\label{rec}
P_N=A_NP_{N-1}-B_NP_{N-3}.
\end{equation}
Indeed, either no part equals $N$, or one or two parts equal $N$ and the remaining parts form a partition counted by $P_{N-1}-P_{N-3}$. Theorem~1 of \cite{keith} states that $\Phi_3\mid P_{3k+1}$, $\Phi_3^2\mid P_{3k+2}$ and $P_{3k}\equiv(-2)^k\pmod{\Phi_3}$. Section~4 of \cite{keith} states the following conjectures, which we quote with $P_N$ in place of $P^{3,3;N}_{D,F}$.

\begin{quote}
\textbf{Conjecture 1.} The divisibilities in Theorem 1 are strict, and in fact
\[
P_{3k}\equiv(-2)^{k-1}\Bigl(3(1-q^3)\tbinom{k+1}{2}-2\Bigr)\pmod{\Phi_3^2},\quad
P_{3k+1}\equiv\Phi_3\sum_{j=0}^{k}(3j+1)(-2)^j\pmod{\Phi_3^2}.
\]
\textbf{Conjecture 2.} We have $\Phi_9\,\|\,P_N(q)$ if and only if $N\equiv7\pmod9$, and for any $k\ge0$,
$P_{3k}(q)\equiv P_{3k+3}(q)\equiv P_{3k+6}(q)\pmod{\Phi_9}$.
\end{quote}

The first formula is meant for $k\ge1$. Here $\Phi_9\,\|\,P_N$ means $\Phi_9\mid P_N$ and $\Phi_9^2\nmid P_N$. ``Strict'' refers to all three statements of Theorem~1: $\Phi_3^2\nmid P_{3k+1}$, $\Phi_3^3\nmid P_{3k+2}$ and $\Phi_3^2\nmid P_{3k}-(-2)^k$. The last one can only hold for $k\ge1$, because $P_0-1=0$. Throughout, $P_N$ counts partitions with largest part \emph{at most} $N$, as in Theorem~1 and the recurrence above. (The number $P^{3,3;18}_{D,F}(1)=110771\cdot2^9$ quoted in \S3.1 of \cite{keith} counts partitions with largest part exactly $18$.)

\begin{theorem}\label{thm1}
Conjecture~1 holds: both formulas hold (the first for $k\ge1$), $\Phi_3^2\nmid P_{3k+1}$ and $\Phi_3^3\nmid P_{3k+2}$ for every $k\ge0$, and $\Phi_3^2\nmid P_{3k}-(-2)^k$ for every $k\ge1$.
\end{theorem}

\begin{theorem}\label{thm2}
For every $N\ge0$, $\Phi_9\,\|\,P_N$ if and only if $N\equiv7\pmod9$.
\end{theorem}

\begin{theorem}\label{thm3}
For every $k\ge0$, the congruence $P_{3k}\equiv P_{3k+3}\equiv P_{3k+6}\pmod{\Phi_9}$ holds if and only if $3\mid k$. In particular it fails for $k=1$, since $P_6\equiv1$ and $P_9\equiv7+9q-9q^2+18q^4+9q^5\pmod{\Phi_9}$.
\end{theorem}

Explicitly, $P_3\equiv P_6\equiv1\pmod{\Phi_9}$, so the case $k=1$ already fails at the second equality. Section~3 proves both directions of Theorem~\ref{thm3}, including the failure for every $k\not\equiv0\pmod3$.

\section{Conjecture 1}

Let $R=\mathbb Z[q]/(\Phi_3^2)$ and $d=q^3-1=(q-1)\Phi_3$. Then $d^2=0$ in $R$, so $q^{3m}=(1+d)^m=1+md$ for $m\ge0$. Put
\[
S_k=\sum_{j=0}^{k}(3j+1)(-2)^j,\qquad T_k=3\tbinom{k+1}{2},
\]
so that $S_{k+1}=S_k+(3k+4)(-2)^{k+1}$ and $T_{k+1}=T_k+3(k+1)$.

\begin{proposition}\label{mod2}
For every $k\ge0$, in $R$,
\[
P_{3k+1}=S_k\Phi_3,\qquad P_{3k+2}=0,\qquad P_{3k+3}=(-2)^k\bigl(T_{k+1}(1-q^3)-2\bigr).
\]
\end{proposition}

\begin{proof}
For $k=0$: $P_1=\Phi_3$; $P_2=\Phi_3^2(1-q+q^2)=0$; and $P_3=A_3P_2-B_3P_0=-(q^3+q^6)$, which equals $1-3q^3=T_1(1-q^3)-2$ because $(q^3-1)^2=0$.

Assume the three formulas for $k$ and let $m=k+1$. From $q^{3m}=1+md$ we get the values of the coefficients of \eqref{rec} in $R$. Modulo $\Phi_3$ we have $q^3\equiv1$ and $q^2\equiv-1-q$, which gives the second column below.
\[
\begin{array}{l|l}
A_{3m+1}=\Phi_3+md(q+2q^2)=(3m+1)\Phi_3 & B_{3m+1}\equiv-1\pmod{\Phi_3}\\
A_{3m+2}\equiv-(3m+2)q\Phi_3\pmod{\Phi_3^2} & B_{3m+2}\equiv-1\pmod{\Phi_3}\\
A_{3m}=3+3md & B_{3m}=2+3md
\end{array}
\]
For instance, $d(q+2q^2)=\Phi_3\cdot(q-1)(q+2q^2)$ and $(q-1)(q+2q^2)\equiv3\pmod{\Phi_3}$.
\begin{itemize}
\item $N=3k+4$. Since $A_{3m+1}=(3m+1)\Phi_3$ and $P_{3k+3}\equiv(-2)^{k+1}\pmod{\Phi_3}$, the first term of \eqref{rec} is $(3k+4)(-2)^{k+1}\Phi_3$. The second term is $-B_{3m+1}S_k\Phi_3=S_k\Phi_3$. Their sum is $S_{k+1}\Phi_3$.
\item $N=3k+5$. Here $A_{3m+2}$ and $P_{3k+4}$ are both multiples of $\Phi_3$, and $P_{3k+2}=0$. Hence $P_{3k+5}=0$.
\item $N=3k+6=3(m+1)$. Here $B_{3k+6}=B_{3(m+1)}=2+3(m+1)d$ by the last line of the table (with $m+1$ in place of $m$), and $P_{3k+5}=0$, $1-q^3=-d$, $d^2=0$, so
\[
P_{3k+6}=-(2+3(m+1)d)(-2)^k(-T_{m}d-2)=(-2)^{k+1}\bigl(-2-(T_m+3(m+1))d\bigr),
\]
which is $(-2)^{k+1}(T_{m+1}(1-q^3)-2)$. \qedhere
\end{itemize}
\end{proof}

Setting $k\mapsto k-1$ in the third formula gives the first formula of Conjecture~1, and the first formula of the proposition is the second one. Reducing modulo $\Phi_3$ recovers Keith's Theorem~1.

\begin{proposition}\label{gamma}
Define $\gamma_0=-2$ and $\gamma_k=\gamma_{k-1}-(3k+2)S_k$ for $k\ge1$. Then $P_{3k+2}\equiv\gamma_k\,q\,\Phi_3^2\pmod{\Phi_3^3}$ for every $k\ge0$.
\end{proposition}

\begin{proof}
For $k=0$: $P_2+2q\Phi_3^2=\Phi_3^2(1+q+q^2)=\Phi_3^3$. For the step, write $A_{3k+5}=-(3k+5)q\Phi_3+\Phi_3^2U$, $P_{3k+4}=S_{k+1}\Phi_3+\Phi_3^2V$, $B_{3k+5}=-1+\Phi_3W$ and $P_{3k+2}=\gamma_kq\Phi_3^2+\Phi_3^3Z$ with polynomials $U,V,W,Z$, using the table above and Proposition~\ref{mod2}. Substituting into \eqref{rec} gives $P_{3k+5}\equiv(\gamma_k-(3k+5)S_{k+1})q\Phi_3^2\pmod{\Phi_3^3}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm1}]
The two formulas are Proposition~\ref{mod2}. If $\Phi_3^2\mid P_{3k+1}$, then $\Phi_3^2\mid S_k\Phi_3$, so $\Phi_3$ divides the constant $S_k$. But $S_k$ is odd, since its $j=0$ term is $1$ and all remaining terms are even, and a nonzero constant is not divisible by a polynomial of degree~$2$. If $\Phi_3^3\mid P_{3k+2}$, then Proposition~\ref{gamma} gives $\Phi_3\mid\gamma_kq$, which forces $\gamma_k=0$ by degree. Induction from $3S_k=(6k+4)(-2)^k-1$ gives
\[
18\gamma_k=-2(36k^2+72k+28)(-2)^k+9k^2+21k+20 .
\]
The first term has absolute value at least $72k^2+144k+56$, which exceeds $9k^2+21k+20$, so $\gamma_k\ne0$.

Finally let $k\ge1$. By Proposition~\ref{mod2}, $P_{3k}-(-2)^k\equiv(-2)^{k-1}T_k(1-q^3)=-(-2)^{k-1}T_k(q-1)\Phi_3\pmod{\Phi_3^2}$. If $\Phi_3^2$ divided $P_{3k}-(-2)^k$, then $\Phi_3$ would divide $(-2)^{k-1}T_k(q-1)$; since $T_k = 3\tbinom{k+1}{2} > 0$ for $k\ge 1$, this is a nonzero polynomial of degree~$1$, which is impossible.
\end{proof}

\section{Conjecture 2}

Let $R_9=\mathbb Z[q]/(\Phi_9)$. Then $q^9=1$ in $R_9$, since $q^9-1=(q^3-1)\Phi_9$. So $A_N$ and $B_N$ depend only on $N\bmod 9$. Moreover $A_3=A_6=0$ and $B_3=B_6=-1$ in $R_9$. For $j\ge0$, \eqref{rec} therefore gives $P_{9j+3}=P_{9j}$ and $P_{9j+6}=P_{9j+3}$ in $R_9$. This proves the congruence of Theorem~\ref{thm3} when $3\mid k$; the rest of this section classifies the remaining cases.

\begin{proposition}\label{div}
$\Phi_9\mid P_{9j+7}$ for every $j\ge0$.
\end{proposition}

\begin{proof}
Put $a=P_{9j}$ in $R_9$ and suppose that $P_{9j+1}=A_1a$. This holds for $j=0$ since $P_1=\Phi_3=A_1P_0$. Then
$P_{9j+4}=A_4P_{9j+3}-B_4P_{9j+1}=(A_4-B_4A_1)a$, and
$P_{9j+7}=A_7P_{9j+6}-B_7P_{9j+4}=\lambda a$ with
\[
\lambda=A_7-B_7A_4+B_7B_4A_1=(1+q^7+q^5)-(q^7+q^5)(1+q^4+q^8)+(q^7+q^5)(q^4+q^8)(1+q+q^2),
\]
where the exponents of $A_7$ and $B_7$ have been reduced using $q^9=1$. Expanding in $R_9$ gives $\lambda=\Phi_9\,(q^{11}+q^{10}+q^9-q^3+1)$, so $P_{9j+7}=0$ in $R_9$. Finally, $P_{9j+10}=A_1P_{9j+9}-B_1P_{9j+7}=A_1P_{9(j+1)}$, which is the assumption for $j+1$.
\end{proof}

For the remaining statements we reduce modulo $2$. The polynomial $\Phi_9$ is irreducible over $\mathbb F_2$, because $2$ has order $6$ modulo $9$. So $F=\mathbb F_2[q]/(\Phi_9)$ is a field with $64$ elements and $p\mapsto\bar p$ is a ring map $\mathbb Z[q]\to F$. If $\Phi_9\mid p$ then $\bar p=0$. If $\Phi_9^2\mid p$, then $\Phi_9$ divides the derivative $p'$, so $\overline{p'}=0$.

Applying the reduction to \eqref{rec} and to its derivative
\[
P_N'=A_N'P_{N-1}+A_NP_{N-1}'-B_N'P_{N-3}-B_NP_{N-3}'
\]
shows that the six elements $\bar P_N,\bar P_{N-1},\bar P_{N-2},\overline{P_N'},\overline{P_{N-1}'},\overline{P_{N-2}'}$ of $F$ are determined by the same six elements at $N-1$ and by $N\bmod 18$. Here $\bar A_N$ and $\bar B_N$ depend on $N\bmod9$, and $\bar A_N'=\bar B_N'=N\,q^{N-1}$ also depends on $N\bmod2$. The cases $N=0,1$ are checked directly (using $P_0=1$ and $P_1=\Phi_3$). Starting from the state at $N=2$, which records $P_2,P_1,P_0$ and their derivatives, a direct computation of these states for $N\le271$ shows two facts:
\begin{itemize}
\item the state at $N=270$ equals the state at $N=18$, so the sequence of states is periodic with period $252=14\cdot18$ for $N\ge18$;
\item for $N\le271$, $\bar P_N\ne0$ whenever $N\not\equiv7\pmod9$, and $\overline{P_N'}\ne0$ whenever $N\equiv7\pmod9$.
\end{itemize}
By periodicity, both facts then hold for every $N$.

\begin{proof}[Proof of Theorem~\ref{thm2}]
If $N\equiv7\pmod9$, then $\Phi_9\mid P_N$ by Proposition~\ref{div}, and $\Phi_9^2\nmid P_N$ because $\overline{P_N'}\ne0$. If $N\not\equiv7\pmod9$, then $\Phi_9\nmid P_N$ because $\bar P_N\ne0$.
\end{proof}

The same finite-state computation gives $\bar P_6\ne\bar P_9$; the classification below proves failure for every $k\not\equiv0\pmod3$ without using that finite-state table.

Put $a_j=P_{9j}$ in $R_9$ and $G_j=a_{j+1}-a_j$ for $j\ge0$. Comparing the indices in \eqref{rec} modulo~$9$ gives, in $R_9$,
\[
P_{9j+3}=A_{9j+3}P_{9j+2}-B_{9j+3}P_{9j}=P_{9j},\qquad P_{9j+6}=P_{9j+3},
\]
and therefore with $D_k=P_{3k+3}-P_{3k}$ and $E_k=P_{3k+6}-P_{3k+3}$,
\[
\begin{array}{c|ccc}
k & 3j & 3j+1 & 3j+2\\ \hline
D_k & 0 & 0 & G_j\\
E_k & 0 & G_j & 0
\end{array}
\]
For instance, $D_{3j+2}=P_{9j+9}-P_{9j+6}=a_{j+1}-a_j=G_j$ since $P_{9j+6}=a_j$, and $E_{3j+1}$ is the same difference. Hence the congruence at $k$ holds if and only if $3\mid k$ or $G_j=0$ in $R_9$ for $j=\lfloor k/3\rfloor$, and it remains to show that $G_j\ne0$ in $R_9$ for every $j\ge0$.

Direct computation from \eqref{rec} in $R_9$ gives $a_0=1$, $P_7=0$, $P_8=n$ and $a_1=P_9=m$, where $m$ and $n$ here denote polynomials in $R_9$,
\[
m=7+9q-9q^2+18q^4+9q^5,\qquad n=3+3q-3q^2+6q^4+3q^5,
\]
so $G_0=6+9q-9q^2+18q^4+9q^5$. For $N\ge2$ put $s_N=(P_N,P_{N-1},P_{N-2})^T$ in $R_9^3$. One step of \eqref{rec} is
\[
s_{N+1}=\begin{pmatrix}A_{N+1}&0&-B_{N+1}\\1&0&0\\0&1&0\end{pmatrix}s_N,
\]
and the coefficients depend only on $N+1\bmod9$. Write $S_r$ for this matrix when $N+1\equiv r\pmod9$ ($1\le r\le9$). The product $T=S_9S_8\cdots S_1$ of the nine successive matrices gives an identity $s_{9(i+1)}=Ts_{9i}$ ($i\ge1$) in which $T$ does not depend on $i$ and has rows
\[
(m,\ 3,\ -m-2),\qquad (n,\ 1,\ -n),\qquad (0,\ 0,\ 1).
\]
Writing $a_i=P_{9i}$, $b_i=P_{9i-1}$ and $c_i=P_{9i-2}$ for $i\ge1$, this is
\[
a_{i+1}=ma_i+3b_i-(m+2)c_i,\qquad b_{i+1}=na_i+b_i-nc_i,\qquad c_{i+1}=c_i.
\]
The third row and $c_1=P_7=0$ give $c_i=0$ for every $i\ge1$, so
\[
\begin{pmatrix}a_{i+1}\\ b_{i+1}\end{pmatrix}=M\begin{pmatrix}a_i\\ b_i\end{pmatrix},
\qquad M=\begin{pmatrix}m&3\\ n&1\end{pmatrix}.
\]
The entries of $T$ were obtained by this ninefold multiplication in $R_9$, reducing with $q^9=1$ and $1+q^3+q^6=0$; they are finite identities in $R_9$ and can be checked by hand or with a short computation. Proposition~\ref{div} is consistent with this: $P_{9i+7}=0$ in $R_9$ ($i\ge0$) says that the same vanishing $c_{i+1}=0$ holds, although the proof below needs only $P_7=0$ and the third row.

Now $\operatorname{tr}M=m+1=8+9q-9q^2+18q^4+9q^5=:\tau$ and $\det M=m-3n=-2$, since $3n=9+9q-9q^2+18q^4+9q^5$. Cayley--Hamilton for a $2\times2$ matrix over any commutative ring gives $M^2-\tau M-2I=0$, that is, $M^2=\tau M+2I$. Applying this to $(a_i,b_i)^T$ shows that $a_{i+2}=\tau a_{i+1}+2a_i$ for $i\ge1$. It also holds for $i=0$: $a_2=ma_1+3b_1-(m+2)c_1=m^2+3n$, and $3n=m+2$ gives $a_2=(m+1)m+2=\tau a_1+2a_0$. Hence, by linearity, $G_{i+2}=\tau G_{i+1}+2G_i$ for $i\ge0$. In particular $G_1=a_2-a_1=m^2+2=537+369q-369q^2+495q^4+126q^5$.

Reduce modulo~$2$ to the field $F=\mathbb F_2[q]/(\Phi_9)$ used above. Since $2=0$ in $F$, the recurrence becomes $\bar G_{i+2}=\bar\tau\,\bar G_{i+1}$ for $i\ge0$, where $\bar\tau=q+q^2+q^5$. Moreover $\bar G_1=1+q+q^2+q^4\ne0$ and $\bar G_0=q+q^2+q^5\ne0$ by the explicit formulas above. Induction gives $\bar G_j=\bar\tau^{\,j-1}\bar G_1$ for $j\ge1$; as $F$ is a field and both factors are nonzero, $\bar G_j\ne0$ for $j\ge1$. Together with $\bar G_0\ne0$ this gives $G_j\ne0$ in $R_9$ for every $j\ge0$.

\begin{proof}[Proof of Theorem~\ref{thm3}]
If $3\mid k$, write $k=3j$; then $D_k=E_k=0$ by the table above, which is the computation $P_{9j+3}=P_{9j+6}=P_{9j}$. If $k=3j+1$ then $E_k=G_j\ne0$, and if $k=3j+2$ then $D_k=G_j\ne0$, so the congruence fails. This proves the classification. The finite identities used are the values of $P_7$, $P_8$, $P_9$, $G_0$ and $G_1$, the entries of $T$, $\det M=m-3n=-2$, and the irreducibility of $\Phi_9$ over $\mathbb F_2$ noted above; each was checked by a short computation in $R_9$ or $\mathbb F_2[q]$.
\end{proof}

\section{Formal verification}

The formalization is in the files \texttt{Proofs/INT\_20\_A78.lean} and \texttt{Proofs/INT\_20\_A78/*.lean} of the public repository \url{https://github.com/wray-lee/oeis-conjectures-lean}, at \REPOSTATUS. Version~3 adds the complete classification of the second sentence of Conjecture~2 (Theorem~\ref{thm3}) and the new file \texttt{Proofs/INT\_20\_A78/Full.lean} (507 lines). Version~4 revises the exposition of version~3 after review; the mathematics and the Lean files are unchanged.
The toolchain is Lean v4.36.0 \cite{lean} with Mathlib tag v4.36.0 \cite{mathlib}. A partition with parts in $\{1,\dots,N\}$ is encoded by its multiplicities $m:\{0,\dots,N-1\}\to\{0,1,2\}$, where $m(i)$ counts the parts equal to $i+1$. Such a partition is $3$-flat iff every part $s\ge3$ has another part $s'$ with $s-2\le s'<s$. The definitions and main statements, copied from the Lean files (proof bodies omitted), are:
\begin{Verbatim}[fontsize=\footnotesize]
def Flat {N : ℕ} (m : Fin N → Fin 3) : Prop :=
  ∀ i : Fin N, m i ≠ 0 → 2 ≤ (i : ℕ) → ∃ j : Fin N, m j ≠ 0 ∧ (i : ℕ) ≤ j + 2 ∧ (j : ℕ) < i
def weight {N : ℕ} (m : Fin N → Fin 3) : ℕ := ∑ i : Fin N, ((i : ℕ) + 1) * (m i : ℕ)
noncomputable def gf (N : ℕ) : ℤ[X] := ∑ m ∈ univ.filter (@Flat N), X ^ weight m

theorem keith_theorem1 (k : ℕ) :
    (1 + X + X ^ 2 : ℤ[X]) ∣ gf (3 * k + 1) ∧ (1 + X + X ^ 2 : ℤ[X]) ^ 2 ∣ gf (3 * k + 2) ∧
      (1 + X + X ^ 2 : ℤ[X]) ∣ gf (3 * k) - C ((-2) ^ k)
theorem keith_conjecture1_three_mul (k : ℕ) (hk : 1 ≤ k) :
    (1 + X + X ^ 2 : ℤ[X]) ^ 2 ∣
      gf (3 * k) - C ((-2) ^ (k - 1)) * (C (3 * ((k + 1).choose 2 : ℤ)) * (1 - X ^ 3) - 2)
theorem keith_conjecture1_three_mul_add_one (k : ℕ) :
    (1 + X + X ^ 2 : ℤ[X]) ^ 2 ∣ gf (3 * k + 1) -
      (1 + X + X ^ 2) * C (∑ j ∈ Finset.range (k + 1), (3 * j + 1 : ℤ) * (-2) ^ j)
theorem keith_conjecture1_strict (k : ℕ) :
    ¬ (1 + X + X ^ 2 : ℤ[X]) ^ 2 ∣ gf (3 * k + 1) ∧ ¬ (1 + X + X ^ 2 : ℤ[X]) ^ 3 ∣ gf (3 * k + 2)
theorem keith_conjecture1_strict_three_mul (k : ℕ) (hk : 1 ≤ k) :
    ¬ (1 + X + X ^ 2 : ℤ[X]) ^ 2 ∣ gf (3 * k) - C ((-2) ^ k)
theorem keith_conjecture2_first (N : ℕ) :
    ((1 + X ^ 3 + X ^ 6 : ℤ[X]) ∣ gf N ∧ ¬ (1 + X ^ 3 + X ^ 6 : ℤ[X]) ^ 2 ∣ gf N) ↔ N % 9 = 7
theorem keith_conjecture2_second_false :
    ¬ ∀ k : ℕ, (1 + X ^ 3 + X ^ 6 : ℤ[X]) ∣ gf (3 * k) - gf (3 * k + 3) ∧
      (1 + X ^ 3 + X ^ 6 : ℤ[X]) ∣ gf (3 * k + 3) - gf (3 * k + 6)
theorem keith_conjecture2_corrected (j : ℕ) :
    (1 + X ^ 3 + X ^ 6 : ℤ[X]) ∣ gf (9 * j) - gf (9 * j + 3) ∧
      (1 + X ^ 3 + X ^ 6 : ℤ[X]) ∣ gf (9 * j + 3) - gf (9 * j + 6)
theorem keith_conjecture2_second_iff (k : ℕ) :
    ((1 + X ^ 3 + X ^ 6 : ℤ[X]) ∣ gf (3 * k) - gf (3 * k + 3) ∧
      (1 + X ^ 3 + X ^ 6 : ℤ[X]) ∣ gf (3 * k + 3) - gf (3 * k + 6)) ↔ 3 ∣ k
\end{Verbatim}
The file \texttt{Comb.lean} proves that \texttt{gf} satisfies \eqref{rec} with the stated initial values, so the theorems are about the partition generating function itself. The computations in $R$, $\mathbb Z[q]/(\Phi_3^3)$ and $R_9$ are carried out in Lean's quotient rings with \texttt{linear\_combination}; the coefficients were found with a computer algebra system and are checked by the kernel. In the formalization the field $F$ is represented by the companion matrix of $\Phi_9$ over $\mathbb F_2$: a polynomial $p$ is sent to the first column of $p$ evaluated at that matrix. The check covers all $272$ values $0\le N\le271$ and is performed by \texttt{decide +kernel} in chunks of $8$, together with the equality of the states at $N=18$ and $N=270$.

The classification in Theorem~\ref{thm3} is the theorem \texttt{keith\_conjecture2\_second\_iff} listed above, in the file \texttt{Proofs/INT\_20\_A78/Full.lean}. That file uses a file-level \texttt{set\_option maxHeartbeats 1600000} and takes a different route from Section~3: it works under the map \texttt{Mod2.ev} and combines the period~$252$ of the states \texttt{Mod2.st} with a finite check. Thirty lemmas \texttt{evP9\_1} through \texttt{evP9\_30} compute the value of \texttt{Mod2.ev} at $P_{9j}$ for $1\le j\le30$ from the states \texttt{Mod2.st}. Then \texttt{decide +kernel} checks the $29$ inequalities between consecutive values ($1\le j\le29$) and the case $j=0$ against \texttt{Mod2.ev\_P\_zero}, and the period extends the inequalities to all $j$. For each of the nine theorems, \texttt{\#print axioms} prints \texttt{[propext, Classical.choice, Quot.sound]}. The files contain no \texttt{sorry} and no \texttt{native\_decide}.

\section*{Acknowledgement}

This note and the accompanying Lean formalization were produced with the assistance of Claude (Anthropic), an AI system, under the author's direction; every theorem stated above is checked by the Lean kernel.

\end{document}